\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{073aff4b49be4b222372422605e3bc8cc88fd530fe316b5a8caef974374ac1d9}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Ft}{\mathbb F_2}

\newcommand{\dist}{\operatorname{dist}}

\title{Real filtrations of $\mathbb F_2^n$ as EPR-pair distances of spectral points over fields without expanders for spectral points}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Real filtrations of $\mathbb F_2^n$ realised by EPR-pair distances without expanders}

\hypersetup{
  pdftitle={Real filtrations of F\textunderscore 2\textasciicircum n as EPR-pair distances of spectral points over fields without expanders for spectral points},
  pdfauthor={Yifeng Li},
  pdfsubject={A field has expanders for spectral points if some family of regular symmetric multigraphs of one degree and unbounded order satisfies a uniform Poincare inequality for the squared EPR-pair distances log\_2 F(e\_ab) of every spectral point F over the field. We prove that over every field without such expanders, every finite set of real filtrations of F\_2\textasciicircum n with the building distance is realised, up to one positive scale, by EPR-pair distances between parties of a single spectral point. The statement is proved in Lean 4.},
  pdfkeywords={asymptotic spectrum of tensors, spectral points, EPR pairs, real filtrations, buildings, expanders, Poincare inequality, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
A field has expanders for spectral points if some family of regular symmetric multigraphs of one
degree and unbounded order satisfies a uniform Poincar\'e inequality for the squared EPR-pair
distances $\log_2F(e_{ab})$ of every spectral point $F$ over the field. We prove that over every
field without such expanders, every finite set of real filtrations of $\Ft^n$ with the building
distance is realised, up to one positive scale, by EPR-pair distances between parties of a single
spectral point. The statement is proved in Lean~4.
\end{abstract}


This note registers the theorem of batch \texttt{B0011} of \cite{clarelab2026math}. Over every
field without expanders for spectral points, it places finite configurations of real filtrations
of $\Ft^n$ at the parties of one spectral point so that the building distance becomes a positive
multiple of the distance measured by EPR pairs. The theorem below
states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

As in the Lean statements, the field $k$ may lie in any universe of Lean, and the sets of parties
and the basis sets of tensors lie in the universe \texttt{Type}.

\emph{Tensors.} Let $k$ be a field and $J$ a finite set of parties. A tensor $T$ over $k$ with
parties $J$ consists of finite sets $B_j$ for $j\in J$ and coefficients
$T\in k^{\prod_{j\in J}B_j}$. A tensor $Y$ with basis sets $B_j$ \emph{restricts} to a tensor $X$
with basis sets $C_j$ if there are matrices $L_j\in k^{C_j\times B_j}$ with
$X(c)=\sum_{b}\prod_{j\in J}L_j(c_j,b_j)\,Y(b)$ for all $c$. The tensor product $T\otimes U$ of
tensors with basis sets $B_j$ and $B'_j$ has basis sets $B_j\times B'_j$ and coefficients
$T(b)U(b')$. Their direct sum $T\oplus U$ has basis sets $B_j\sqcup B'_j$ and coefficients
$(T\oplus U)(x)=\sum_{b:\,\iota(b)=x}T(b)+\sum_{b':\,\iota'(b')=x}U(b')$, where $\iota$ and
$\iota'$ apply the two inclusions at every party. The unit tensor has one-element basis sets and
coefficient $1$. For parties $a,b\in J$ the EPR pair $e_{ab}$ has the basis set
$\{0,1\}$ at $a$ and at $b$ when $a\ne b$, the basis set $\{0,1\}^2$ at $a$ when $a=b$, and
one-element basis sets elsewhere; its coefficient is $1$ where the index at $a$ equals the index
at $b$ (when $a=b$, where the two coordinates of the index at $a$ agree), and $0$ otherwise.

\emph{Spectral points.} A spectral point $F$ over $k$ with parties $J$ assigns a real number
$F(T)\ge0$ to every tensor $T$ over $k$ with parties $J$ such that $F(X)\le F(Y)$ whenever $Y$
restricts to $X$, $F$ of the unit tensor is $1$, $F(T)=0$ whenever all coefficients of $T$ vanish,
$F(T\oplus U)=F(T)+F(U)$ and $F(T\otimes U)=F(T)F(U)$. Its EPR-pair distance is
$\delta_F(a,b)=\log_2F(e_{ab})$ for $a,b\in J$.

\emph{Expanders.} A field $k$ \emph{has expanders for spectral points} if there are $d\in\N$ and
$\gamma\in\R$ such that for every positive integer $N$ there are $n\ge N$ and a symmetric
$n\times n$ matrix $G$ over $\N$ with all row sums equal to $d$ such that
\[
  \frac1{n^2}\sum_{u,v=1}^{n}\delta_F(x_u,x_v)^2\le\frac{\gamma}{n}\sum_{u,v=1}^{n}
  \frac{G_{uv}}{d}\,\delta_F(x_u,x_v)^2
\]
for every finite set $J$, every spectral point $F$ over $k$ with parties $J$ and every map
$x\colon\{1,\dots,n\}\to J$. Here, as in Lean, $G_{uv}/d=0$ when $d=0$.

\emph{Real filtrations.} Let $E=\Ft^n$. A real filtration of $E$ is a map
$w\colon E\to\R\cup\{\infty\}$ with $w(v)=\infty$ exactly for $v=0$, $w(cv)=w(v)$ for every
nonzero scalar $c$, and $\min(w(u),w(v))\le w(u+v)$ for all $u,v$. A basis $b_1,\dots,b_n$ of $E$
is adapted to $w$ if $w(\sum_ic_ib_i)=\min_{i:\,c_i\ne0}w(b_i)$ for all coefficients $c$, the
minimum over the empty set being $\infty$. The building distance of two real filtrations $f$ and
$g$ of $E$ is
\[
  \dist(f,g)=\inf\Bigl\{\Bigl(\sum_{i=1}^{n}\bigl(f(b_i)-g(b_i)\bigr)^2\Bigr)^{1/2} :
  b_1,\dots,b_n\text{ a basis of }E\text{ adapted to }f\text{ and to }g\Bigr\},
\]
where, as in Lean, the infimum of the empty set is $0$.

\begin{theorem}[Finite sets of real filtrations of $\Ft^n$ are realised by EPR-pair distances of
spectral points over fields without expanders for spectral points]\label{thm:main}
Let $k$ be a field that does not have expanders for spectral points. For all $n,m\in\N$ and all
real filtrations $p_1,\dots,p_m$ of $\Ft^n$ there are a finite set $P$ with at least two elements,
a spectral point $F$ over $k$ with parties $P$, parties $a_1,\dots,a_m\in P$ and a real number
$c>0$ such that $\dist(p_i,p_j)=c\,\delta_F(a_i,a_j)$ for all $i,j\in\{1,\dots,m\}$.
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\cite[Theorem~1.2, p.~3]{OAIEuclid} states that over every field there is a spectral flat of every
positive finite dimension, a spectral flat of dimension $d$ being a copy of $\R^d$ with compatible
spectral prices under which every binary wire costs its Euclidean length
\cite[Section~1.3, p.~3]{OAIEuclid}. By \cite[Definition~11.1, p.~54]{OAIEuclid}, a field has
ports if it admits a family of regular symmetric multigraphs of unbounded order and bounded degree
and a constant $\gamma$ such that the mean squared distance of two uniform vertices is at most
$\gamma$ times the mean squared length of a step of the graph, for every graph of the family and
every assignment into a spectral space over the field.

For the $m$-dimensional subspaces of $\Ft^{2m}$ with the metric
$\sigma_m(U,V)=(\dim(U+V)-m)^{1/2}$, \cite[Sections~2.1 and~2.2, Proposition~11.2$'$]{XGPorts}, marked
there as an unreviewed derivation, states that if for some $m$, a power of two in the proof it
follows, $\sigma_m$ is not a spectral metric over a field $F$, then $F$ has ports.
\cite[Section~1.2]{XGMiddle} shows that $U\mapsto U\oplus U^0$, with $U^0$ the annihilator of $U$
in the dual space, embeds the subspaces of $\Ft^N$ with the metric
$(\dim(U+V)-\dim(U\cap V))^{1/2}$ isometrically into the $N$-dimensional subspaces of
$\Ft^N\oplus(\Ft^N)^*$ with $\sigma_N$. \cite[Section~3.4]{XGPorts} asks which Hadamard spaces are
spectral, and \cite[Section~3.3(b)]{XGPorts} considers among them the Euclidean cone over the
spherical building of $\mathrm{GL}_N(\Ft)$.

New is \cref{thm:main}: every finite set of real filtrations of $\Ft^n$ with the building
distance, for every $n$, is realised by the EPR-pair distances of one spectral point over every
field without expanders for spectral points.

\section{Lean}\label{sec:lean}

{\raggedright The formal proof is in the directory \path{batches/B0011} of
\cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0011}{\texttt{\rev}}. Tensors, spectral
points, EPR-pair distances and realisation up to scale are those of the Lean library of
\cite{OAIMath} (directory \path{lean/OAI/Computability/VPVNP}, by OpenAI), shipped in
\path{batches/B0011/vendor/OAI} as \texttt{OAI.Computability.VPVNP.WireTensor.SpectralPoint},
\texttt{SpectralPoint.wireDistance} and \texttt{RealizableUpToScale}; the directory
\path{batches/B0011/vendor/Lemmata} holds files of \cite{Lemmata} on which that library depends.
The file \path{batches/B0011/B0011/Statements/Main.lean} defines expanders for spectral points as
\texttt{B0011.HasSpectralPointExpanders}, real filtrations as \texttt{B0011.RealFiltration},
adapted bases as \texttt{B0011.IsAdaptedBasis}, the building distance as
\texttt{B0011.buildingDist}, and the statement of \cref{thm:main} as the proposition
\texttt{B0011.Statements.RealFiltrationsRealizable}. The file
\path{batches/B0011/B0011/Verify.lean} proves it as the theorem \texttt{B0011.R0036} and prints its
axioms. The batch is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}